\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Undecidability of Private Randomized Two-Party Computation},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\Z}{\mathcal Z}
\newcommand{\D}{\mathcal D}

\newcommand{\eps}{\varepsilon}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Succ}{\operatorname{Succ}}
\newcommand{\law}{\mathcal L}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{20}\selectfont Undecidability of Private Randomized\\[2pt]Two-Party Computation}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Given a rational distribution on a common output for each pair of
private inputs, can two parties sample it with perfect privacy and
almost-sure termination? We prove that this question is undecidable.
Even distinguishing exact implementation from a strictly positive
infimum of simulation error is undecidable.
Security is against either passive corruption, with independent
private randomness and no setup.

The task can be a rational mixture of seven fixed tasks on $169$ by
$22$ inputs with $1{,}353$ possible outputs. Every output has probability
bounded away from zero on every input. In the positive case a protocol
with a geometric tail uses at most $47/35$ bits in expectation on
each input. Every exact protocol needs unbounded worst-case communication.
The positive distance in the negative case can depend on the instance.

We reduce from emptiness for a fixed probabilistic finite automaton.
The two input posteriors change one at a time. We choose their terminal
values so that a family of separately convex tests forces an inequality
for every word of the automaton, even for protocols with vanishing
simulation error. In the converse direction a protocol follows a random
word and realizes the prescribed output probabilities exactly.
The same reduction makes rational point membership in a fixed
rank-one convex hull undecidable.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a study of open questions in secure computation
with OpenAI's Codex. He asked for independent attempts to find errors
in the proposed solutions and for comparisons with prior work.
He selected private randomized computation for further development
after the review identified a reduction with fixed input and output
alphabets.

OpenAI's GPT-6.3 Astra developed the undecidability reduction using
three cyclic levels. Codex adapted it to a fixed automaton, developed
the argument using separately convex functions and derived the
seven-task mixture and communication bounds. Codex wrote the paper.
Separate Codex agents reviewed the proofs, identified the consequence
for laminate recognition and formalized the reduction in Lean.
Codex formalized unrestricted matrix membership.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Can two parties privately sample a prescribed common output?
Alice has an input $\xi$, Bob has an input $\psi$, and a table
$G_z(\xi,\psi)$ specifies the probability that both should output $z$.
Each party should learn only what its own input and the common
output reveal. The parties have independent private randomness,
communicate by discrete messages and have no setup.

Data and Prabhakaran~\cite[Section~2 and Theorems~1--2]{DP}
study this problem with almost-sure termination. They characterize
tasks with a kernel of at most three outputs and tasks admitting
two-round protocols. Basu, Khorasgani, Maji and
Nguyen~\cite[Theorems~1--2]{BKMN22} give decision procedures when
the input includes a bound on rounds or bits. What happens if
termination is required with probability one and there is no fixed
bound on the length of an execution?

Write $d(G)$ for the infimum of the worst-input total variation
error in simulating the view of either passive party jointly with
both outputs. Section~\ref{sec:model} gives the definition.
Exact implementation requires a protocol and simulators attaining
zero error. Statistical feasibility means $d(G)=0$.

\begin{theorem}\label{thm:main}
There are seven fixed rational tables $G^1,\ldots,G^7$ with $169$
Alice inputs, $22$ Bob inputs and $1{,}353$ common outputs such that
the following problem is undecidable. Given a rational probability
vector $\pi$ on seven elements, distinguish the two cases for
$G=\sum_{j=1}^7\pi_jG^j$.
\begin{enumerate}
\item There is an exact protocol with rational transition probabilities,
a geometric tail for communication and expected cost at most $47/35$
bits on every input pair.
\item $d(G)>0$.
\end{enumerate}
Every $\pi$ falls in one of the two cases. All entries of all these
tables exceed a fixed positive constant. For each $z$ the matrix
$(G_z(\xi,\psi))_{\xi,\psi}$ has rank one.
No computably enumerable set of rational tables contains every table
in the first case and excludes every table in the second.
\end{theorem}

The input describes the law of the output. The index of a mixture
component is never supplied to the parties. The positive lower bound
on the table entries holds across the entire family. The lower bound
on simulation error in the second case is instance dependent.

\begin{corollary}\label{cor:cost}
For every $\alpha>0$ one can choose the seven tables so that the
expected communication in the first case is at most $1+\alpha$ bits
on every input. In each such family every positive instance needs
unbounded worst-case communication for exact implementation.
The least worst-case number of messages achieving error $\eps$ on a
positive instance is $\Theta(\log(1/\eps))$ as $\eps\downarrow0$.
The same bound holds in bits, uniformly over the positive instances
of the chosen family.
\end{corollary}

A second construction uses $168$ by $21$ inputs and $1{,}344$ outputs.
Its entries are rational polynomials of degree at most two in $\pi$.
This smaller construction already gives undecidability and the
non-enumerability conclusion.
In Appendix~\ref{sec:laminate} we also ask whether one can recognize
membership in a fixed rank-one convex hull. Only a rational query
matrix is given. Even a procedure required to halt just on members
is impossible for a particular finite rational set.

\pa{Proof idea}
Under a product prior on the inputs, every message changes only
the sender's input posterior. Its average over the possible
messages is the original posterior. A perfectly private protocol
must end with a prescribed pair of posteriors for each output.
Approximate security forces the same constraint in mean, even
when the protocol's two outputs can disagree occasionally.

We encode a probability vector in one posterior and the current
vertex of a directed graph in the other. Each outgoing edge applies
a linear map to the vector. The graph has a path for every word of
a fixed probabilistic finite automaton. A protocol can follow paths
of unbounded length while stopping quickly in expectation.
It succeeds if all the vectors reached on all paths are nonnegative.

The difficulty is to rule out an entirely different protocol.
A separately convex function of the two posteriors can only increase
in expectation. Its value at the root is therefore bounded by its
maximum on the prescribed terminal pairs, even in the limit of
vanishing error. We show that these inequalities force all the
path constraints. The key step isolates a single outgoing edge.
A bilinear form tests one coordinate after the remaining word.
A penalty excludes spurious contributions from other predecessors
of the edge's endpoint. No property of the candidate protocol's
internal states has to be shared by competing protocols.

\pa{Related work}
Aumann and Hart~\cite{AH} studied processes in which one of two
coordinates splits at a time, including almost-sure stopping
and convergence. Their bi-martingales give the underlying Jensen
inequalities. The geometric approach to secure computation
in~\cite{BKMN22} also keeps track of output probabilities.
Here support constraints suffice for the impossibility proof.
For the protocol we compute every terminal mass.

Existence of a protocol with some deterministic finite bound
is a separate decision problem. The FOCS announcement
of Basu et al.~\cite{BKMN25} concerns the union over finite bounds.
Their subsequent paper~\cite[Theorem~2, Remarks~1.22 and~1.27,
footnote~1]{BKMN26} proves the geometric result when the individual
direction spaces have dimension one, covering binary inputs.
A companion paper~\cite{Finite} proves undecidability for the
finite-bound problem by a different reduction. The distinction is
essential here. No table in the construction of Theorem~\ref{thm:main}
admits an exact protocol of bounded depth.

\section{Private protocols and posterior distributions}\label{sec:model}

Let $\X,\Y,\Z$ be finite nonempty sets. A task $G$ assigns a probability
law $G(\xi,\psi)$ on $\Z$ to each $(\xi,\psi)\in\X\times\Y$.
Both parties receive the same draw $Z$ in the ideal experiment.
Throughout the paper $G_z(\xi,\psi)>0$.

A protocol is a tree of finite transcripts. Each internal vertex
specifies the next sender and a finite or countable message alphabet.
The sender uses its input, the transcript and its private randomness.
The two random tapes are independent of one another and of the inputs.
Both parties recognize a terminal transcript, where they compute their
own outputs $Z_A,Z_B\in\Z$ locally. Termination is almost sure on
every input. Private tapes may be infinite sequences of independent
fair bits. We allow arbitrary measurable local rules for the lower
bound. For the upper bound it suffices to sample finite rational laws
using fair bits and almost-surely terminating rejection sampling.
When counting bits we use a binary prefix code for the possible
messages at each prefix, known to both parties. Deterministic
singleton messages can be suppressed. Thus a bound on bits gives
a bound on the number of remaining messages.

The view $V_P$ of party $P$ includes its input, private tape,
transcript and output. A simulator $S_P$ is a randomized map from
the local input and ideal output to a view. For $i_A=\xi$ and
$i_B=\psi$ define
\begin{equation}\label{eq:error}
 d(G)=\inf_{\Pi,S_A,S_B}
 \max_{\xi,\psi,\,P\in\{A,B\}}
 \TV\bigl(\law(V_P,Z_A,Z_B\mid \xi,\psi),\
          \law(S_P(i_P,Z),Z,Z\mid \xi,\psi)\bigr).
\end{equation}
Here $\TV$ is the supremum of probability differences over events,
or half the $\ell^1$ distance for countable laws. In particular both
security comparisons retain the correlation with the outputs.

\subsection{The splitting rule}

For analysis give the inputs independent uniform laws $u,v$.
At each positive-probability transcript prefix the two local records,
consisting of input and tape, are conditionally independent.
Indeed, following a prescribed prefix imposes one event on Alice's
record and one on Bob's. This remains true after appending a message
by either party, including a report of that party's output.

Thus the conditional input law at each node is a product $p\otimes q$.
An Alice message leaves $q$ fixed and replaces $p$ by $p_j$ with
probabilities $\theta_j$ satisfying $p=\sum_j\theta_jp_j$.
A Bob message has the symmetric description. Conversely Alice
realizes such a split by sending $j$ on input $\xi$ with probability
\begin{equation}\label{eq:bayes}
  \theta_j\frac{p_j(\xi)}{p(\xi)}
\end{equation}
when $p(\xi)>0$. At a null local input any rule suffices. Bayes'
formula proves the claim. We call a tree of these splits starting
at $(u,v)$ a \emph{posterior tree}. In a marked tree each terminal
transcript $t$ carries a label $z(t)\in\Z$.

Define the target mass and the conditional input distribution
for a label by
\[
 \lambda_z=\sum_{\xi,\psi}u_\xi v_\psi G_z(\xi,\psi),
 \qquad R_z(\xi,\psi)=\frac{u_\xi v_\psi G_z(\xi,\psi)}{\lambda_z}.
\]
Write $\sigma_t$ for the prior probability of a terminal transcript,
$\mu$ for its label distribution and $(p_t,q_t)$ for its posteriors.
The discrepancy of the marked tree is
\begin{equation}\label{eq:disc}
 D=\|\mu-\lambda\|_1+
    \sum_t\sigma_t\|p_t\otimes q_t-R_{z(t)}\|_1.
\end{equation}

\begin{lemma}\label{lem:posterior}
Let $\gamma=\min_{\xi,\psi,z}G_z(\xi,\psi)$.
A protocol with simulators of error at most $\eps$ gives a
marked posterior tree, using at most one additional message, with
$D\le 6(1+2/\gamma)\eps$. Conversely, an almost-surely terminating
marked posterior tree with $D=0$ gives an exact protocol.
\end{lemma}

\begin{proof}
Append Alice's output to the transcript and use it as the mark.
Let $P_{\xi\psi}$ be the real law of the original transcript and
Alice's output. Write $U_{\xi z},W_{\psi z}$ for the transcript
marginals of the two ideal simulators, allowing a default transcript
if necessary. Projecting the two comparisons in~\eqref{eq:error}
gives
\[
 \TV(P_{\xi\psi},\,G_z(\xi,\psi)U_{\xi z}(t))\le\eps,\qquad
 \TV(P_{\xi\psi},\,G_z(\xi,\psi)W_{\psi z}(t))\le\eps ,
\]
where the expressions on the right inside $\TV$ denote laws of
$(t,z)$. By the triangle inequality and restriction to each $z$,
\[
 \TV(U_{\xi z},W_{\psi z})\le 2\eps/G_z(\xi,\psi).
\]
Fix $\psi_0$ and put $W_z=W_{\psi_0z}$. Replacing every
$U_{\xi z}$ by $W_z$ costs at most $2\eps/\gamma$ in total variation.
This comparison divides only by prescribed output probabilities.

Let $P$ now include the prior inputs and the appended transcript
$s=(t,z)$. Put $Q(\xi,\psi,s)=\lambda_z R_z(\xi,\psi) W_z(t)$.
Then $\|P-Q\|_1\le\delta=2(1+2/\gamma)\eps$. Marginalization gives
$\|\mu-\lambda\|_1\le\delta$ and
$\sum_s|\sigma_s-\lambda_zW_z(t)|\le\delta$.
Replacing the latter masses in $Q$ by $\sigma_s$ costs at most
$\delta$ in $\ell^1$. The resulting distance from $P$ is exactly
the second term of~\eqref{eq:disc}, so $D\le 3\delta$.

In the other direction implement the splits by~\eqref{eq:bayes}
and output the mark. Since $D=0$, every ideal label $z$ has
$\mu_z=\lambda_z>0$. Sample a transcript with probabilities
$\sigma_t/\lambda_z$ on $z(t)=z$. The posterior identity gives
the real joint law of inputs, transcript and outputs. Conditional
on the transcript and its own input and output, a party's tape law
is independent of the other input and output. Appending this
conditional tape therefore gives the full required simulation.

More generally, comparing only the transcript jointly with both
outputs gives the same attainable errors as~\eqref{eq:error}.
Projection proves one inequality. For the other, append the tape
using the same conditional law in both experiments, with arbitrary
values on null events. This is a common probability kernel, so
total variation cannot increase. In the ideal experiment the
party's own output is the ideal label, available to its simulator.
\end{proof}

\subsection{A necessary inequality at the root}

We construct tasks by choosing positive masses $\lambda_z$ and
posterior pairs $(p_z,q_z)$ satisfying
\begin{equation}\label{eq:tensor}
 \sum_z\lambda_z p_z\otimes q_z=u\otimes v,\qquad
 G_z(\xi,\psi)=\frac{\lambda_z p_z(\xi)q_z(\psi)}{u_\xi v_\psi}.
\end{equation}
Then $R_z=p_z\otimes q_z$. We will work in affine coordinates
$x,y$ for $p,q$. The coordinate maps are affine isomorphisms
between the respective sum-one hyperplanes. Denote the inverse images
of the two probability simplices by $\D_X,\D_Y$ and write
$\D=\D_X\times\D_Y$. This is a compact product of convex sets.
Let $o$ represent $(u,v)$ and $K=\{(x_z,y_z):z\in\Z\}$ the
prescribed pairs in these coordinates.

A continuous function on $\D$ is \emph{separately convex} if it is
convex in each variable with the other fixed. Define
\begin{equation}\label{eq:hull}
 H=\{w\in\D:\ g(w)\le\max_K g\ \text{for every continuous
 separately convex }g\}.
\end{equation}
This is a compact set with convex sections in either coordinate.

\begin{lemma}\label{lem:hull}
If $d(G)=0$ for a task of the form~\eqref{eq:tensor}, then $o\in H$.
\end{lemma}

\begin{proof}
Use almost-surely terminating trees with $D\to0$ from
Lemma~\ref{lem:posterior}.
Marginalization contracts $\ell^1$ distance. The two inverse affine
maps are Lipschitz, so the expected distance from the terminal
point to the pair prescribed by its mark tends to zero.
For any fixed test $g$ in~\eqref{eq:hull}, uniform continuity and
boundedness give a terminal expectation at most $\max_K g+o(1)$.
Indeed, for any fixed distance threshold the probability of exceeding
it tends to zero, and the modulus of continuity controls the remainder.
At a split, only one coordinate changes and its mean stays fixed.
Apply Jensen's inequality through any finite depth, keeping stopped
points fixed. Bounded convergence then bounds $g(o)$ by the
terminal expectation.
\end{proof}

This argument uses only the support of the prescribed pairs.
The weights in~\eqref{eq:tensor} will be essential for proving
exact implementation.

\section{Encoding every path by terminal pairs}\label{sec:graph}

We first give the construction for a directed graph. There are
three levels of seven vertices each, with every vertex joined to
all seven vertices of the next level, cyclically. We call this
the core. We may also include a source $s$ with one edge $s\to i_0$
to a chosen core vertex and no incoming edge. Two facts about this
graph will matter. No edge has a reverse edge, and no two successors
of a vertex are joined by an edge.

At vertex $i$ let the register be a column vector of length $m_i$.
Each edge $i\to k$ carries a linear map $M_{ik}$ from its source
register to its target register, preserving the sum of the entries.
The maps can have negative coefficients. Write $\Delta_m$ for the
simplex of probability vectors of length $m$, $E_i$ for insertion
in block $i$ of the direct sum of the registers, $f_a$ for a register
basis vector and $e_i$ for a vertex basis vector. The raw coordinates
$x=(x^i)_i$ and $y=(y_i)_i$ each have sum one. At vertex $i$ with
register $b$ the pair is
\[
 S_i(b)=(E_i b,e_i).
\]

Fix $0<c\le1/56$, let $d=1/2$ and put
$C_i=c|\Succ(i)|$, where $\Succ(i)=\{k:i\to k\}$. Define
\begin{equation}\label{eq:XY}
 X_i(b)=\frac{E_i b-c\sum_{i\to k}E_kM_{ik}b}{1-C_i},
 \qquad Y_{ik}=\frac{e_i-d e_k}{1-d}.
\end{equation}
The following pairs form $K$. Each pair is assigned its own label.
\begin{equation}\label{eq:wells}
 A_{ia}=(X_i(f_a),e_i)\quad(1\le a\le m_i),\qquad
 B_{ika}=(E_k f_a,Y_{ik})\quad(i\to k,\ 1\le a\le m_k).
\end{equation}
Take any compact product $\D$ in the two sum-one hyperplanes with
convex factors containing all these pairs and all $S_i(f_a)$.
Use $H$ from~\eqref{eq:hull}.

\begin{theorem}\label{thm:path}
For every vertex $i$ and every register $b$ of sum one,
$S_i(b)\in H$ if and only if all products of edge maps along
finite paths starting at $i$ send $b$ into the corresponding
probability simplex. The empty path is included.
\end{theorem}

\subsection{The splits when every path is legal}\label{sec:splits}

Suppose all these registers are in their simplices. At $S_i(b)$
split the first coordinate according to
\begin{equation}\label{eq:split-a}
 E_i b=(1-C_i)\sum_a b_a X_i(f_a)
           +c\sum_{i\to k}E_kM_{ik}b .
\end{equation}
The first terms terminate at $A_{ia}$. Each edge term, of weight $c$,
has register $b'=M_{ik}b$ in block $k$. Split the second coordinate by
\begin{equation}\label{eq:split-b}
 e_i=(1-d)Y_{ik}+d e_k .
\end{equation}
On the first branch split $E_k b'$ into its basis vectors with
weights $b'_a$, terminating at $B_{ika}$. On the second branch
continue from $S_k(b')$. All intermediate points belong to $\D$
by convexity of its factors.

The probability of continuing from any vertex is at most
$\rho=7cd\le1/16$. For a separately convex test nonpositive on $K$,
Jensen's inequality through $n$ stages bounds its initial value
by $\rho^n$ times its maximum absolute value on $\D$.
This proves sufficiency in Theorem~\ref{thm:path}.

\subsection{A boundary principle}

We give the elementary localization argument we need. It is related
to Kirchheim's locality principle for rank-one convex hulls, as
stated in~\cite[Theorem~2]{Sz}. Here the tests are separately convex
on a compact product.

\begin{lemma}\label{lem:cut}
Let $(x_0,y_0)\in H$ with $(y_0)_i>0$. Suppose a continuous
separately convex function $g$ is nonpositive on the members of $K$
with $y_i>0$, and $a=g(x_0,y_0)>0$. There is a point of $H$ with
$y_i=0$ and $g\ge a$ that is a limit of points of $H$ with $y_i>0$.
\end{lemma}
\begin{proof}
Fix $0<\delta<(y_0)_i$ and $0<b<a$. Suppose $g<b$ everywhere on
$H\cap\{y_i=\delta\}$. There is a continuous separately convex
$F\ge0$ vanishing on $K$ such that $F\ge g-b$ on the entire slice
$\D\cap\{y_i=\delta\}$. Indeed, zero strictly dominates $g-b$ at
each point of the slice in $H$. At any point outside $H$, subtract
from a separating test its maximum on $K$ and multiply by a sufficiently
large positive constant. This gives strict domination in a neighborhood.
Take the maximum of zero and finitely many such tests by compactness.

Use $\max(F,g-b)$ for $y_i>\delta$ and $F$ elsewhere. This function
is continuous and separately convex. On a segment crossing the plane,
the chord between the two endpoints dominates $F$ throughout.
It also dominates $g-b$ at the crossing and at the upper endpoint,
hence on the upper part of the segment. The cases with no crossing
follow by convexity of each piece. The resulting test vanishes on $K$
and is positive at $(x_0,y_0)$, a contradiction. Thus a point of $H$
on the slice satisfies $g\ge b$. Let $\delta\downarrow0$ and $b\uparrow a$
and use compactness.
\end{proof}

\subsection{Isolating one edge}

Write $s_i=\sum_a x^i_a$ and define the polytopes
\begin{align*}
 P_i&=\conv\bigl(\{X_i(f_a):1\le a\le m_i\}
       \cup\{E_k f_a:i\to k,\ 1\le a\le m_k\}\bigr),\\
 Q_i&=\conv\bigl(\{e_i\}\cup\{Y_{ji}:j\to i\}\bigr).
\end{align*}
For every $(x,y)\in H$ we have
\begin{equation}\label{eq:faces}
 y_i>0\ \Longrightarrow\ x\in P_i,\qquad
 s_i>0\ \Longrightarrow\ y\in Q_i .
\end{equation}
To see this, apply~\eqref{eq:hull} to the nonnegative tests
\[
 (y_i)_+\,\dist(x,P_i),\qquad (s_i)_+\,\dist(y,Q_i),
 \qquad t_+=\max(t,0).
\]
Each test is separately convex and vanishes at the terminal pairs.
In particular, at $X_j(f_a)$ every block other than $j$ has sum
zero or $-c/(1-C_j)$, even for a signed map. Every $x\in P_i$
has $x^i\ge0$ coordinatewise, so $S_i(b)\in H$ implies
$b\in\Delta_{m_i}$.

\begin{lemma}\label{lem:edge}
If $S_i(b)\in H$ and $i\to k$, then $S_k(M_{ik}b)\in H$.
\end{lemma}
\begin{proof}
First take any linear form $\ell$ on the target register with
$\ell(M_{ik}b)>0$. We will find a register $b'$ satisfying
$S_k(b')\in H$ and $\ell(b')>0$. Put
\begin{align}
 L(x,y)&=\ell(x^k)(y_k+d y_i)+cd\,\ell(M_{ik} x^i)y_i,\label{eq:L}\\
 R(y)&=\sum_{j\notin\{i\}\cup\Succ(i)} y_j .\label{eq:R}
\end{align}
At $S_i(b)$, $L=a=cd\,\ell(M_{ik}b)>0$ and $R=0$.
Both expressions vanish at every terminal with $y_i>0$.
Indeed, at $A_{ia}$ the negative block at $k$ in~\eqref{eq:XY}
cancels the second term in $L$. At $B_{ija}$, the block at $i$
vanishes and either $j\ne k$ or $y_k+d y_i=0$.

For each $t\ge0$, apply Lemma~\ref{lem:cut} to $L-tR$,
which is affine in each variable. The first implication
of~\eqref{eq:faces} passes to the boundary limit. Thus the compact
set
\[
 B=\{(x,y)\in H:y_i=0,\ x\in P_i\}
\]
contains a point where $L\ge a+tR$.

On $B$ we have $R\ge0$. Indeed $s_i\ge0$. If $s_i>0$, then
$y\in Q_i$ and only coordinate $i$ can be negative.
If $s_i=0$, the coefficients of all $X_i(f_a)$ in a convex
representation of $x$ in $P_i$ vanish. Thus $x$ consists of
nonnegative successor blocks of total mass one. Some successor
$j$ has $s_j>0$, whence $y\in Q_j$ and only coordinate $j$ can
be negative. Neither possible negative coordinate enters $R$.

Take $t\to\infty$ and pass to a convergent subsequence in $B$.
Boundedness of $L$ gives $R=0$ and $L\ge a>0$ in the limit.
Here $s_i>0$ is impossible. It would imply $y\in Q_i$, so $y_k=0$
because the reverse edge $k\to i$ is absent. Together with $y_i=0$
this gives $L=0$. Consequently $s_i=0$ and there is a positive
successor block $j$. We have $y\in Q_j$. Every predecessor of $j$
other than $i$ lies outside $\{i\}\cup\Succ(i)$, since there are
no edges between successors of $i$. All its contributions to $R$
are nonnegative. Since $R=0$ and $y_i=0$, every predecessor
coordinate is zero, forcing $y=e_j$. This holds for each positive
block, so there is just one. Positivity of $L$ forces $j=k$ and
$\ell(x^k)>0$. This proves the assertion for $\ell$.

Finally $D_k=\{b':S_k(b')\in H\}$ is a compact convex subset of
$\Delta_{m_k}$, by closedness, convexity of the section and
\eqref{eq:faces}. It is nonempty by the assertion for the
coordinate-sum functional. If $M_{ik}b\notin D_k$, strict separation
gives an affine functional positive there and nonpositive on $D_k$.
It can be written as a linear form on the sum-one hyperplane by
multiplying its constant term by the coordinate sum. This contradicts
the assertion for $\ell$.
\end{proof}

Applying Lemma~\ref{lem:edge} successively along any finite path
and using~\eqref{eq:faces} proves necessity in Theorem~\ref{thm:path}.
The argument also explains the penalty in~\eqref{eq:R}. Several
vertices can lead to $k$, and the condition $y_i=0$ alone still
permits a contribution from another predecessor.

\section{A fixed family of signed transitions}\label{sec:automaton}

We use the following undecidability theorem as the computational
input to the proof.

\begin{theorem}[Rote~{\cite[Theorem~1(b) and Table~1]{Rote}}]
\label{thm:Rote}
There are six fixed rational stochastic matrices on seven states
with a single accepting state for which it is undecidable, given a
rational starting distribution $\pi$, whether some word has acceptance
probability strictly greater than $1/7$.
\end{theorem}

Transpose the matrices to act on probability columns and number the
accepting state first. Write the resulting matrices as $P_1,\ldots,P_6$.
We allow the empty word. If the source problem requires a nonempty
word, a decision procedure allowing the empty word would settle it
by testing the six starts $P_j\pi$. The existence of a violating word
is computably enumerable by exact arithmetic. Its complement is
therefore undecidable and cannot be computably enumerable.

We want every word to test the original cutpoint, while the
prescribed output table must stay strictly positive even on a
negative instance. An extra coordinate gives the short words
enough slack to ensure positivity. It decays with the word length,
so it cannot conceal a strict violation.

Adjoin $P_7=I_7$. In addition to the state distribution $p$, keep
a scalar $h$ initially equal to one. Letter $j$ sends $(p,h)$ to
$(P_jp,h/2)$, including for $j=7$. For arbitrary $p\in\R^7$ set
$w=\sum_i p_i$. Define a linear map $F\colon\R^7\times\R\to\R^8$
by $b=F(p,h)$, where
\begin{equation}\label{eq:F}
 \begin{aligned}
 32b_1&=w/7-p_1+16h, &
 32b_j&=w+p_j &&(2\le j\le6),\\
 32b_7&=w+h, &
 b_8&=w-\sum_{j=1}^7 b_j .
 \end{aligned}
\end{equation}
The inverse recovers $w$ by summing $b$, then $h$, then $p_1,\ldots,p_6$,
and finally $p_7$. In particular $F$ is invertible. Put
\begin{equation}\label{eq:M}
 a=F(\pi,1),\qquad M_j=F\,\operatorname{diag}(P_j,1/2)\,F^{-1}.
\end{equation}
Each $M_j$ is a fixed rational sum-preserving map. For a word
$w'=j_1\cdots j_n$ use $M_{w'}=M_{j_n}\cdots M_{j_1}$ and similarly
for $P_{w'}$.

\begin{lemma}\label{lem:clock}
For every starting distribution $\pi$ the following statements hold.
\begin{enumerate}
\item Every coordinate of $M_{w'}a$ is at least $1/224$ for
$|w'|\le4$ and at least $-6/224$ for all words.
\item All the $M_{w'}a$ belong to $\Delta_8$ if and only if no word
over the original six letters has acceptance probability above $1/7$.
\end{enumerate}
\end{lemma}
\begin{proof}
After $n$ letters the vector is $F(P_{w'}\pi,2^{-n})$.
The second through seventh entries in~\eqref{eq:F}, multiplied by
$32$, are at least one. The last entry multiplied by $32$ exceeds
three since the first seven scaled entries sum to at most
$1/7+16+10+2$. The scaled first coordinate is at least $-6/7$,
and is at least $1/7$ when $n\le4$.

A negative first coordinate gives an accepting probability above
$1/7$ after deleting all identity letters. Conversely, append
sufficiently many identity letters to any violating word. They leave
$p$ fixed and make $16h$ smaller than the strict excess. The first
coordinate then becomes negative.
\end{proof}

\section{A positive table on every instance}\label{sec:tables}

Use the core graph of Section~\ref{sec:graph}. Put $m_i=8$ at
every core vertex. Number the seven vertices of each level from
one to seven and give an edge ending at position $j$ the map $M_j$.
Thus every word is read from every core vertex.
Fix a core start $i_0$ and a rational $c\in(0,1/56]$. We use
$\tau=cd$ and $\rho=7\tau$. There are two choices of root.
\begin{enumerate}
\item In the smaller construction the graph consists of the core.
The root is $S_{i_0}(a)$.
\item In the affine construction add the source $s$ with $m_s=1$
and $M_{s i_0}(t)=t a$. The root is $S_s(1)$.
\end{enumerate}
Write $i_*,b_*$ for the start vertex and its register in either
construction and $o=(x_*,y_*)=S_{i_*}(b_*)$. In both graphs
the path condition of Theorem~\ref{thm:path} is the emptiness
condition of Lemma~\ref{lem:clock}.

\subsection{Prescribing the masses}

Consider the linear equations in register vectors $h_i$
\begin{equation}\label{eq:flow}
 h_i={\bf1}_{i=i_*} b_*+\tau\sum_{j\to i}M_{ji}h_j ,
\end{equation}
where the initial term is zero in every block other than $i_*$.
We assign masses
\begin{equation}\label{eq:masses}
 \lambda_{A_{ia}}=(1-C_i)(h_i)_a,\qquad
 \lambda_{B_{ika}}=c(1-d)(M_{ik}h_i)_a .
\end{equation}
The equations involve signed matrices. The next lemma is needed
before these expressions can be interpreted as probabilities.

\begin{lemma}\label{lem:positive}
The equations~\eqref{eq:flow} have a unique solution affine in
$\pi$ with rational coefficients. All masses in~\eqref{eq:masses}
are affine in $\pi$ with rational coefficients and satisfy
$\lambda_z\ge\tau^5/448$ in either construction.
\end{lemma}
\begin{proof}
The only effect of the source is to change the initial multiplier
in the core equations. Write $b=1$ in the smaller construction and
$b=\tau$ with the source, since then $h_s=1$.
Decode each core block as $(p_i,t_i)=F^{-1}h_i$ and set
$w_i=\sum_j (p_i)_j$. If $i$ is in position $j$ of its level, then
\[
 (p_i,t_i)=b{\bf1}_{i=i_0}(\pi,1)
       +\tau\sum_{k\to i\text{ in the core}}(P_jp_k,t_k/2).
\]
The linear part has nonnegative entries and maximum row sum at
most $49\tau<1$. Indeed, every coordinate receives terms from
seven predecessors and at most seven entries per predecessor,
each at most $\tau$. Hence the system is invertible and the
solution is nonnegative in these coordinates. Equivalently,
a negative minimum $m$ would have to satisfy $m\ge49\tau m>m$.
Applying the same reasoning to both signs of a homogeneous
solution proves uniqueness. The core matrix is fixed and rational,
so the solution has rational coefficients and is affine in $\pi$.

We now compare the total probability and the clock. Number the
levels modulo three with $i_0$ at level zero. For $q=\tau$ take
$u_i=w_i$, and for $q=\tau/2$ take $u_i=t_i$. Writing
$U_l=\sum_{i\text{ at level }l}u_i$ gives
\[
 u_i=b{\bf1}_{i=i_0}+qU_{l-1},\quad
 U_0=b+7qU_2,\qquad U_1=7qU_0,\qquad U_2=7qU_1 .
\]
Thus $U_l=b(7q)^l/(1-(7q)^3)$ for $l=0,1,2$.
In particular $w_i\ge b\tau^3\ge\tau^4$. Halving $q$ in
$qU_{l-1}$ costs a factor at most $8/(1-\rho^3)$, while the
initial term stays fixed. Since $\rho\le1/16$, we obtain
\begin{equation}\label{eq:margin}
             \frac{15}{128}w_i\le t_i\le w_i .
\end{equation}

Before and after one further edge, the probability coordinates
are nonnegative with sum $w_i$ and the clock is between
$15w_i/256$ and $w_i$. In~\eqref{eq:F} the first scaled coordinate
is therefore at least $(1/7-1+15/16)w_i>w_i/14$. Each of the
next six is at least $w_i$. The bound for the last coordinate
in Lemma~\ref{lem:clock} scales by $w_i$. Consequently each
coordinate used in~\eqref{eq:masses} is at least $\tau^4/448$.
At the source the same bound holds for $1$ and $a$. Multiplying
by the prefactors, each at least $\tau$, proves the claim.
\end{proof}

\begin{lemma}\label{lem:normal}
The terminal pairs satisfy
$\sum_z\lambda_z x_z\otimes y_z=x_*\otimes y_*$.
In particular the masses sum to one and the means of the two
coordinates are $x_*,y_*$.
\end{lemma}
\begin{proof}
Expanding the contributions of all labels of types $A$ and $B$
respectively gives
\begin{align*}
 &\sum_i\left(E_i h_i-c\sum_{i\to k}E_kM_{ik}h_i\right)\otimes e_i,\\
 &c\sum_{i\to k}E_kM_{ik}h_i\otimes(e_i-d e_k).
\end{align*}
The terms with $E_kM_{ik}h_i\otimes e_i$ cancel. The coefficient
in block $i$ paired with $e_i$ is
$h_i-\tau\sum_{j\to i}M_{ji}h_j$. Equation~\eqref{eq:flow}
leaves exactly the root tensor. Every coordinate vector in the
identity has sum one, so summing over either or both indices proves
the remaining claims.
\end{proof}

\subsection{Embedding as posterior distributions}

Give Alice one possible input per register coordinate and Bob one
per vertex. With the corresponding uniform priors $u,v$, set
\begin{equation}\label{eq:embed}
 p(x)=u+\eta(x-x_*),\qquad q(y)=v+\eta(y-y_*).
\end{equation}
Choose one rational $\eta>0$ for the entire family, so that at
all terminal pairs and all $S_i(f_a)$ the density ratios $p_\xi/u_\xi$
and $q_\psi/v_\psi$ lie in $[1/2,2]$. This is effective. Each raw
coordinate and each root coordinate is affine in $\pi$. Evaluate
their differences at the seven unit distributions and choose
$\eta$ small enough that every absolute scaled difference is at
most half the corresponding prior entry. The bounds then hold
for every $\pi$ by convexity. They also hold at every point used
by the splits in Section~\ref{sec:splits} when the path condition
holds.

Use $p_z=p(x_z)$ and $q_z=q(y_z)$ in~\eqref{eq:tensor}.
Lemma~\ref{lem:normal} implies the required identity after the
two affine maps by expansion. This gives a normalized rational
table with
\begin{equation}\label{eq:uniform}
  G_z(\xi,\psi)\ge \lambda_z/4\ge\tau^5/(4\cdot448)
\end{equation}
for every input and label. Each output matrix is the outer product
of two positive vectors, up to a positive scalar.

The core gives $21\cdot8=168$ Alice inputs, $21$ Bob inputs and
$21\cdot8+21\cdot7\cdot8=1{,}344$ labels. Its terminal pairs are
fixed, while $x_*$ varies affinely. Thus $p_z$ and $\lambda_z$
are affine in $\pi$, and $q_z$ is fixed. Each entry of $G$ has
degree at most two.

The source adds one input to each side, one $A$ label and eight
$B$ labels. Now the root is fixed. The only varying terminal
pair is
\[
 A_{s1}=\left(\frac{E_s1-cE_{i_0}a}{1-c},\,e_s\right).
\]
Its mass $1-c$ is constant. Every other terminal has fixed
coordinates and an affine mass, including the eight labels on
the source edge. Consequently the entire table is affine in
$\pi$ and equals $\sum_{j=1}^7\pi_jG^j$, where $G^j$ is the table
at the $j$th unit distribution. In fact these seven tables are
linearly independent. Average the eight output probabilities
$G_{B_{s i_0 k}}$ on the source edge over the uniform input pair.
By~\eqref{eq:masses}, the resulting vector is $\tau F(\pi,1)$.
Division by $\tau$ and application of $F^{-1}$ recover $\pi$
linearly. The seven unit-start tables thus map to the seven
coordinate vectors.

\section{Security and undecidability}\label{sec:decision}

\begin{proposition}\label{prop:equiv}
For every rational starting distribution $\pi$ and either table
in Section~\ref{sec:tables} the following statements are equivalent.
\begin{enumerate}
\item No word of the six-letter automaton has acceptance probability
strictly above $1/7$ from $\pi$.
\item There is an exact protocol with rational transitions and
a geometric tail for communication.
\item $d(G)=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
Suppose first that no word violates the cutpoint.
Lemma~\ref{lem:clock} permits all splits in Section~\ref{sec:splits}.
Apply~\eqref{eq:embed} and implement each split by~\eqref{eq:bayes}.
The two parties know the current register from the public path and
the task description. All calculations use rational numbers.

Under the prior, the probability of completing $n$ transitions
without stopping is at most $\rho^n$. At any reachable prefix with
posteriors $(p,q)$, its probability on input $(\xi,\psi)$ divided
by its prior probability equals $p_\xi q_\psi/(u_\xi v_\psi)\le4$.
Summing over prefixes just after the $n$th transition gives
\begin{equation}\label{eq:tail}
 \Pr_{\xi,\psi}(\text{at least }n\text{ completed transitions})
       \le4\rho^n .
\end{equation}
Each stage has at most three messages of bounded bit length.
In particular termination is almost sure on every input.

It remains to prove that the masses are the prescribed ones.
Let $\widehat h_i$ be the sum, over visits to $i$, of the register
at a visit times its prior probability. The sum converges absolutely
by the geometric bound and the simplex constraint.
Each visit to $j$ with register $b$ contributes to the next visit
at $i$ along $j\to i$ with relative weight $\tau$ and register
$M_{ji}b$. Adding the initial visit shows that $\widehat h$ solves
\eqref{eq:flow}. Uniqueness gives $\widehat h=h$. Summing the exit
weights in~\eqref{eq:split-a} and~\eqref{eq:split-b} now gives
exactly~\eqref{eq:masses}. The terminal posteriors are those of
their labels, so $D=0$ and Lemma~\ref{lem:posterior} gives exact
security. The conditional transcript in the simulator can also
be sampled by running the protocol on independent prior inputs
until the desired label occurs. A local tape conditional on the
transcript and local input can be sampled by rejection using
only the local messages and the prescribed incoming messages.
These events have positive probability whenever needed.

Exact implementation implies $d(G)=0$. Conversely, if $d(G)=0$,
Lemma~\ref{lem:hull} puts the raw root in $H$, using the compact
inverse simplices in~\eqref{eq:embed}. Theorem~\ref{thm:path}
then puts every register reached by every word in its simplex.
Lemma~\ref{lem:clock} excludes a violating word.
\end{proof}

\pa{Communication}
In the core Alice has eight possible exits and seven possible edges.
Four bits specify her choice. Bob uses one bit if an edge was chosen,
and Alice uses three more bits if Bob takes the exit. Thus each
core visit costs at most eight bits. The numbers of bits in these
messages are determined by the preceding transcript.

In the affine construction Alice first sends a single bit. With
prior probability $1-c$ it resolves $A_{s1}$ immediately.
On the other branch Bob sends one bit and Alice may need three bits
for the exit. The probability of this branch is at most $4c$ on
any input, by the same density bound as in~\eqref{eq:tail}.
Under the prior, allow $23/5$ bits for a core visit including
all later communication. Conditional on an edge, the corresponding
allowance starting with Bob's bit is
$1+(3+23/5)/2=24/5$. The core allowance holds by backward induction
for every finite truncation, since $4+7c(24/5)\le23/5$, and hence
in the limit by monotone convergence. The expected cost after the
source bit is therefore at most $c(24/5)$ under the prior.
Applying the density bound to each prefix that incurs a further
cost gives
\begin{equation}\label{eq:cost}
 \E_{\xi,\psi}[\text{bits}]\le 1+4c(24/5)\le47/35 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the affine construction at $c=1/56$. Proposition~\ref{prop:equiv}
and~\eqref{eq:cost} give the dichotomy. The map from a rational
starting distribution to its rational table is computable by
Section~\ref{sec:tables}, without examining the infinite collection
of words. Thus a decision procedure would contradict
Theorem~\ref{thm:Rote}. If a computably enumerable set separated
the positive tables from the negative ones, its preimage under this
map would enumerate the emptiness predicate. Enumerating violating
words in parallel would then decide the problem. The same argument
applies to the smaller construction with the cost guarantee of
Proposition~\ref{prop:equiv}.
\end{proof}

It follows, for example, that neither exact implementation nor
statistical feasibility admits a computably enumerable complete
system of positive certificates. The same applies to any class
between them.

\begin{corollary}\label{cor:gap}
There is no total computable function assigning a positive rational
number $r(G)$ to each rational table in the affine family with
$d(G)\ge r(G)$ whenever $d(G)>0$.
\end{corollary}
\begin{proof}
Suppose such a function exists. On an input $\pi$ compute the
table and its proposed bound. Enumerate finite protocols and
transcript simulators with rational probabilities. Check
normalization and the local dependence of each move. Compute the
worst-input total variation distance for the transcript jointly
with both outputs. Stop if this is less than $r(G)/4$.
By Lemma~\ref{lem:posterior} and its proof, acceptance is impossible
on negative instances.

On positive instances cut off the exact protocol at depth $n$.
Use fixed outputs on unfinished paths. For each ideal label keep
the simulator probabilities of the old leaves and assign the
remaining mass to one leaf of the truncated tree. The retained
probabilities are rational by exactness, dividing the joint
probability at any fixed compatible input by its positive output
probability. On every input the two laws share the mass of all
retained leaves. Their distance is thus at most the probability
of still running after $n$ messages, which tends to zero.
This procedure would semidecide emptiness.
\end{proof}

\section{Worst-case message complexity}\label{sec:depth}

The same table can be easy in expectation and impossible to sample
exactly in any bounded number of messages. We prove a quantitative
form of this distinction.

Work in raw coordinates with the sum of the two $\ell^1$ distances.
Consider the union $\mathcal U$ of the following compact products,
omitting the second kind at vertices without a predecessor.
\begin{equation}\label{eq:products}
 X_i(\Delta_{m_i})\times\{e_i\},\qquad
 E_k(\Delta_{m_k})\times\conv\{Y_{ik}:i\to k\}.
\end{equation}
They lie inside $\D$, contain all terminals between them and
exclude the root. Their first projections are pairwise disjoint.
Indeed on $X_i(\Delta_{m_i})$ the sum in block $i$ is
$1/(1-C_i)>1$ and all other block sums are nonpositive,
whereas $E_k(\Delta_{m_k})$ has its sole nonzero block sum equal
to one. Their second projections are also pairwise disjoint.
Each convex combination of $Y_{ik}$ with fixed $k$ has exactly
one negative entry, at $k$, and every $e_i$ is nonnegative.
At the root the second coordinate is $e_{i_*}$, but the first
coordinate has block sum one at $i_*$.

\begin{lemma}\label{lem:quant}
Let $\mathcal U$ be a finite union of at least two nonempty compact
convex products inside a compact convex product $\D$, with
pairwise disjoint projections
in each coordinate. There is $K_0>1$ such that for every split
from $w$ to $w_j$ with probabilities $\theta_j$ in either coordinate,
\[
 \dist(w,\mathcal U)\le K_0\sum_j\theta_j\dist(w_j,\mathcal U).
\]
\end{lemma}
\begin{proof}
Take $\delta>0$ smaller than half the minimum separation between
distinct projections on either side, and let $B_0$ be the diameter
of $\D$. If the unchanged coordinate lies at distance at least
$\delta$ from every corresponding projection, each child distance
is at least $\delta$. Otherwise a unique product $V$ has projection
closer than $\delta$. Any child whose closest product is different
has distance to $\mathcal U$ at least $\delta$. In either case
the estimate follows with $K_0=2+B_0/\delta$. In the second case
use convexity of distance to $V$ and
\[
 \dist(w_j,V)\le K_0\dist(w_j,\mathcal U)
\]
for every child. The argument also holds for countable splits by
boundedness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cost}]
Choose $c$ using~\eqref{eq:cost}. Let a protocol use at most $h$
messages with error at most $\eps$. Append Alice's output as in
Lemma~\ref{lem:posterior} and keep stopped branches fixed.
Iterating Lemma~\ref{lem:quant} through $h+1$ levels gives
\[
 0<\dist(o,\mathcal U)
 \le K_0^{h+1}\E\dist((x_T,y_T),\mathcal U)
 \le K_0^{h+1}\frac{12}{\eta}(1+2/\gamma)\eps .
\]
For the last inequality the two terminal marginal distances sum
to at most twice the joint distance, the inverse maps scale by
$1/\eta$ and every prescribed pair lies in $\mathcal U$.
For a uniform estimate, distinct first projections have distance
at least $2c$. To compare $X_i(\Delta_{m_i})$ with $E_i(\Delta_{m_i})$,
the block sum at $i$ and its complement give distance at least
$2C_i/(1-C_i)$. For all other pairs a block sum differs by at least
one, giving distance at least two. Distinct second projections also
have distance at least two, by comparing the negative coordinate or
two distinct unit vectors. The same estimates give
$\dist(o,\mathcal U)\ge 2c$. The diameter of $\D$ is $4/\eta$.
Thus with $\delta=c/2$, $K_0=2+8/(c\eta)$ and
$\gamma_0=\tau^5/(4\cdot448)$ the bound is
\[
 \eps\ \ge\ \frac{c\eta}{6(1+2/\gamma_0)}\,K_0^{-h-1}.
\]
This rules out exactness at bounded depth and proves the logarithmic
lower bound in messages and bits.

For the upper bound use the truncation in the proof of
Corollary~\ref{cor:gap}. Under the prior, give an unfinished
stage weight one at its start, two after the edge choice and
one on the final branch waiting for Alice's three-bit reply.
Give stopped branches weight zero. In one message the conditional
mean weight is at most $3/4$ of the current weight. Indeed at a
start it is at most $2\cdot7c$, after the edge choice it is one,
and on the final branch it is zero. The density bound then gives
error at most $4(3/4)^n$ after $n$ messages on each input. This
uses at most $4n$ bits and proves the matching upper bounds.
\end{proof}

\clearpage
\section{Conclusion and Open Questions}

The undecidability of private sampling persists for rational mixtures
of seven fixed positive tasks, even when every positive instance
has an exact protocol using very little communication in expectation.
The obstruction comes from constraints on every finite word that
survive arbitrarily small simulation error.

How small can the input and output alphabets be in
Theorem~\ref{thm:main}? Can the mixture be restricted to the line
segment between two fixed rational tasks?

\clearpage
\appendix
\section{Formal verification}\label{app:formal}

The file \texttt{PrivateSampling.lean} imports Mathlib with Lean
4.36.0. All names below are relative to \texttt{PrivateSampling}.
In \texttt{Reduction.Machine}, \texttt{paper} and
\texttt{paper\_with\_slack} prove \texttt{Reduction.FullResult}
at $47/35$ and $1+\alpha$ for $\alpha>0$, respectively.
They take a six-letter rational stochastic machine on seven states
and \texttt{Reduction.Hard}, the noncomputability hypothesis of
Theorem~\ref{thm:Rote} with the empty word allowed. This automata
theorem is external. The reduction constructs the tables from the
machine without a numerical certificate for its transitions.

\pa{Security}
The theorem \texttt{TapeProtocol.almost\_sure\_iff} identifies
termination by finite cuts with probability one for the two
independent tapes. The theorem \texttt{tape\_achieves\_iff} identifies
attainable full-view and transcript errors for probability rows
and nonempty output alphabet. Both comparisons include both outputs.
The theorems \texttt{Statistical.hull} and \texttt{Graph.necessary}
give the converse via global separately convex tests. In place of
an arbitrary marked tree the positive direction uses the explicit
process \texttt{Walk.exact\_walk}, with a linear forecast for each
label. The tape implementation uses independent uniform real
variables. The conversion of rational draws to fair-bit rejection
sampling is outside the formalization.

\pa{Tables and communication}
In \texttt{Reduction.Machine}, \texttt{clock} and \texttt{path\_iff}
give the path criterion. Theorems \texttt{solution\_rat},
\texttt{payout\_bound}, \texttt{exists\_scale},
\texttt{sampler\_mix} and \texttt{independence} establish the
rational construction, support, mixture and linear independence.
The theorem \texttt{cheap\_fixed} gives rational transitions,
binary codes, expected cost and the tail in messages.
The theorems \texttt{Protocol.clip\_tape} and
\texttt{Graph.depth\_lower} provide explicit exponential estimates
in the depth, from which the logarithmic order follows by taking
logs. Expected cost is expressed by bounds on all finite partial
sums. The theorem \texttt{Reduction.Fixed.undecidable} uses
homogeneous quadratic coefficients for the smaller family.

\pa{Computability and matrices}
A rational code $(a,b,c)\in\mathbb N^3$ denotes $(a-b)/(c+1)$.
The theorem \texttt{Reduction.Machine.safe\_not\_re} uses exact
search for a strict violation. The mixture map on codes is primitive
recursive. The theorem \texttt{Reduction.Machine.no\_tape\_gap}
uses a verifier for finite protocols and simulators.
The theorem \texttt{Graph.prescribed\_iff} uses the actual
barycenter and Jensen tests along all directions of matrix rank one.
The theorem \texttt{Reduction.Fixed.undecidable\_laminates} checks
distinctness, rationality and the promise on the weights.
The proof in \texttt{PrivateSampling.Reduction.Fixed} uses a machine
$A$ satisfying \texttt{Hard}. The existence of such a machine is the
external automaton theorem of Rote. The theorem \texttt{matrix\_hull\_not\_re}
treats rational queries in the two blocks. For the full matrix space
\texttt{slice\_iff} identifies the restriction of the functional hull,
\texttt{readMatrix\_onto} covers every rational matrix, and \texttt{pad\_prim}
proves that insertion of the prescribed zeros is primitive recursive.
The theorems \texttt{ambient\_not\_re} and \texttt{fixed\_matrix\_set} give
non-enumerability with all $378$ entries free, for each ordering
of the coordinates. The latter includes rationality and the count
of $1344$ distinct matrices.

\href{https://github.com/guyz/papers/tree/mpc-v3/2026/mpc/eventual-private-sampling}{Lean sources and verification guide}.

\clearpage
\section{Finite laminates and fixed hulls}\label{sec:laminate}

The smaller construction also gives a consequence for a question
of Guerra and Teixeira da Costa~\cite[Question~1.2]{GT}. A probability
measure $\nu$ of finite support on matrices is a \emph{laminate} if
$f(\int A\,d\nu)\le\int f\,d\nu$ for every real function $f$ convex
on all lines of rank-one direction. Such functions are continuous
by separate convexity in the entries.

\begin{corollary}\label{thm:laminate}
There are $1{,}344$ distinct rational $2\times189$ matrices $T_z$
and a rational $\delta>0$ such that no algorithm, given rational
probabilities $\lambda_z\ge\delta$, accepts exactly the inputs for
which $\sum_z\lambda_z\delta_{T_z}$ is a laminate, even if it may
run forever on other inputs.
\end{corollary}

\begin{proof}
Use the core without the source at $c=1/56$. Place the two blocks
of each pair in~\eqref{eq:wells} in disjoint columns of different rows,
\[
 T_z=J(x_z,y_z),\qquad J(x,y)=
 \begin{pmatrix}x^\top&0\\0&y^\top\end{pmatrix},
 \quad x\in\R^{168},\quad y\in\R^{21}.
\]
The second row identifies a vertex $e_i$ or an edge $2e_i-e_k$.
The first row then distinguishes the eight register coordinates.
These $8(21+147)$ matrices are independent of $\pi$.
The masses~\eqref{eq:masses} are rational affine functions of $\pi$
with floor $\delta=(1/112)^5/448$ and barycenter $J(o)$.
For a safe start the splits of Section~\ref{sec:splits} change one
row at a time. Jensen's inequality passes to the limit by compactness
and the geometric bound on unfinished mass. Proposition~\ref{prop:equiv}
gives exactly the prescribed terminal probabilities.

Conversely, the laminate condition puts $J(o)$ in the hull defined
by bounding each rank-one convex test by its maximum on the atoms.
Linear separation puts this compact hull in their ordinary convex
hull, hence in the image of $J$. To apply the necessity proof of
Theorem~\ref{thm:path}, we give the required tests on the full space.

Write the rows as $(x^\top,v^\top)$ and $(u^\top,y^\top)$.
For affine forms $l,r$ with linear parts $l_0,r_0$ the test
\[
 (l(x))_+(r(y))_+ + \tfrac12\bigl(l_0(u)^2+r_0(v)^2\bigr)
\]
is rank-one convex. On a rank-one line,
$l_0(x')r_0(y')=l_0(u')r_0(v')$. Where both parts are positive
the second derivative is $(l_0(u')+r_0(v'))^2$. Elsewhere it is
nonnegative on smooth pieces, with nonnegative slope jumps.
The squares vanish on the image of $J$. Separating from $P_i$ or
$Q_i$ and using $y_i$ or $s_i$ for the other factor gives~\eqref{eq:faces}.

In~\eqref{eq:L} replace $x_a y_j$ by the minor $x_a y_j-u_a v_j$.
Then $g=L-tR$ is affine on rank-one lines. In Lemma~\ref{lem:cut}
form the dominating maximum on the slice inside a ball of radius
$C$ and include $g(A)-b+\|A\|-C$ in the maximum. For large $C$
this test is nonpositive on the atoms and dominates $g-b$ outside
the ball. The same chord argument applies. Since sections fixing
either row are convex, Lemma~\ref{lem:edge} now forces every path
to be legal. Thus the measure is a laminate exactly for safe starts.
A recognizer would semidecide safety, contradicting
Theorem~\ref{thm:Rote} by parallel search for a violating word.
\end{proof}

This rules out the positive semidecision procedure in
\cite[Proposition~2.1]{GT} for exact rational inputs in general
dimensions. The original recognition question of Kirchheim,
M\"uller and \v Sver\'ak~\cite[Question~5]{KMS} concerns $2\times2$
matrices and remains outside this reduction.

\begin{corollary}\label{cor:point}
There is a fixed set $K$ of $1{,}344$ rational $2\times189$ matrices
for which membership of rational points in the functional rank-one
convex hull $K^{\mathrm{rc}}$ is not computably enumerable.
This holds even for queries in the image of $J$.
\end{corollary}
\begin{proof}
Fix the matrices of Corollary~\ref{thm:laminate}. Given only the
rational starting distribution $\pi$, compute $A=J(o)$ by the
rational affine root map above. If the start is safe, the exhibited
laminate has barycenter $A$. For every rank-one convex $f$,
\[
 f(A)\le\sum_z\lambda_z f(T_z)\le\max_{T\in K} f(T).
\]
This is membership in $K^{\mathrm{rc}}$. Conversely, in the preceding
proof the only use of the assumed laminate in the reverse direction
was to obtain this maximum inequality. The lifted face tests, the cut
and the edge argument apply to $A$ using membership alone. They
force every word to respect the cutpoint. Thus the queried point
belongs exactly for safe starts. Running a recognizer alongside
enumeration of violating words would decide the problem in
Theorem~\ref{thm:Rote}.
\end{proof}

The query specifies no probabilities on the atoms. In general a
failure of Jensen's inequality for one choice of weights need not put
its barycenter outside the hull. Here the reverse implication works
because the separating tests constrain the point itself.
\end{document}